\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=23mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Sharp stability for the spread of Johnson graphs},pdfauthor={Hidenobu Sugawara}}
\definecolor{ink}{RGB}{19,55,80}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\C}{\operatorname{Cov}}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\En}{\mathcal E}
\newcommand{\topic}[1]{\section*{\color{ink}#1}}
\newcommand{\labelled}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\noindent{\color{teal}\small\bfseries COMBINATORICS \quad / \quad PREPRINT v1d \hfill 21 DECEMBER 2026}
\par\noindent{\color{ink}\rule{\textwidth}{1.1pt}}\par\vspace{6pt}
\noindent{\LARGE\bfseries\color{ink} Sharp stability for the spread of Johnson graphs}\par
\medskip\noindent{\large Hidenobu Sugawara}\par
\smallskip\noindent{\small AI-assisted research. A statement of contributions appears on page~\pageref{credits}.}
\labelled{Abstract}How close is a function of nearly maximal variance to a balanced count on the \emph{same} random subset? For $J(n,q)$ we prove that the optimal squared-error coefficient is $n-1$ for even $n\ge8$ and $(n-1)/2$ for odd $n\ge11$, uniformly in $q$. We classify equality. The key step lifts an edge inequality on eleven labels to arbitrary larger slices. Five local certificates suffice for the lifting step, and no further local certificates are needed for $n\ge18$. At smaller orders, three graph examples exceed the parity formula. On $J(7,3)$ we construct 210 nonlinear functions that attain the same ratio as the linear examples.
\topic{1\quad The question and the main theorem}
Let $S$ be uniform on the $q$-subsets of $[n]$, where $n\ge2$ and $1\le q<n$. Two sets are adjacent if they differ by one exchange. Suppose $f$ is real and changes by at most one on each edge. Write
\[
 m=\lfloor n/2\rfloor,\quad k=n-m,\quad c=\frac{q(n-q)}{n(n-1)},\quad
 L_A(S)=|S\cap A|,\quad M=\frac{cmk}{n}.
\]
Call $A$ balanced if $|A|\in\{m,k\}$. Put $V=\V f$, $\Delta=M-V$, and
\[
 \D=\min_{A\ \mathrm{balanced},\,t\in\mathbb R}\E(f(S)-L_A(S)-t)^2
     =\min_{A\ \mathrm{balanced}}\V(f-L_A).
\]
The spread is the maximum variance under the edge constraint \cite{abs,bht}. Meng \cite[Theorem 1]{meng} gives the spread $M$ and its maximizers. In Theorem 2, Meng couples the law of $f$ to a hypergeometric law with a variable number of marks. Its deficit is $cn/4-V$, which equals $\Delta+c/(4n)$ for odd $n$. Here both the original assignment of values to sets and the allowed sizes of $A$ are fixed. The two estimates answer different questions.
\par For example, on $J(8,2)$ take edge indicators of a perfect matching and a four-edge star on eight labels. Both have the same law and variance $6/49$. Yet their distances $\D$ are $27/49$ and $33/98$, respectively. Indeed, for a graph with four edges, $28\C(f,L_A)$ is the degree sum on $A$ minus four when $|A|=4$. The maximum degree sums are four and seven. Thus even the law of $f$ together with its deficit need not determine $\D$.
\labelled{Theorem 1}For $n=8$ or $n\ge10$, the sharp inequality is
\[
 \boxed{\quad\D\le \rho\Delta,\qquad
 \rho=\begin{cases} n-1 & n\ \mathrm{even},\\ (n-1)/2 & n\ \mathrm{odd}.\end{cases}\quad}
\]
Up to additive constants, equality at $\Delta=0$ consists of all balanced $L_A$. At $\Delta>0$ it consists precisely of $\pm L_A$ with $|A|=m-1$.
\par The proof on pages~\pageref{sign}--\pageref{eqcase} and the integer tables in Appendix A use no prior spread bound. Section 6 gives explicit examples outside the range of the theorem.
\newpage
\topic{2\quad A sign partition on the original labels}\label{sign}
We may assume $q\le m$. Under sample complementation $L_A$ becomes $|A|-L_A$, so $V$, $\Delta$, $\D$ and the stated equality families are preserved, using $-L_A=L_{A^c}-r$ on any $r$-slice. Let $X_i=\ind_{\{i\in S\}}$ and $a_i=\C(f,X_i)/c$. Since $\sum X_i=q$, we have $\sum a_i=0$. For $i\ne j$,
\[
 a_i-a_j=\E_R[f(R\cup\{i\})-f(R\cup\{j\})],
\]
where $R$ is a uniform $(q-1)$-subset avoiding both labels. This follows by cancelling samples containing both labels and using $\Pr(i\in S,j\notin S)=c$. Thus the width of $a$ is at most one.
\par Negating $f$ preserves $\D$ because $L_{A^c}=q-L_A$. Since $\sum_i a_i=0$, either all coefficients vanish or both signs occur. Choose the sign of $f$ so at most $m$ coefficients are negative. If both signs occur, put all zeros in $P$. The nonnegative group $P$ and the nonpositive group $Q$ then have sizes
\[
 p=k+s,\qquad b=m-s,\qquad 0\le s<m.
\]
If all coefficients vanish, take any such partition with $s=0$. Both groups are nonempty. Let $\mu,-\nu$ be the group means and $\sigma_P^2,\sigma_Q^2$ their population variances. Define
\[
 B=pb,\quad M_P=cB/n,\quad D=1-\mu-\nu,\quad
 e=(n-2)/n,\quad h_0=1+e.
\]
Here $D\in[0,1]$ is a mean exchange loss, distinct from the distance $\D$. We have $\mu=b(1-D)/n$ and $\nu=p(1-D)/n$. The covariance matrix of $X$ is $c(I-\ind\ind^\top/n)$, so the variance $V_1$ of the linear projection of $f$ satisfies
\[
 V_1=c\sum_i a_i^2=M_P[(1-D)^2+H],\qquad
 H=\frac{\sigma_P^2}{b/n}+\frac{\sigma_Q^2}{p/n}\le D(1-D).
\]
Indeed, in each group $G$ let $u_G$ be the excess of the largest $|a_i|$ over the mean of $|a_i|$. The width bound gives $u_P+u_Q\le D$. Multiplying the upper bound on $|a_i|$ by $|a_i|$ and averaging gives $\sigma_G^2\le u_G\E_G|a_i|$.
\labelled{A necessary inequality}Assume $\D\ge\rho\Delta$, including all violations and all equalities. This also includes every case with $\Delta<0$. Let $C=\max_{A\ \mathrm{balanced}}\C(f,L_A)$. Write the sum of the $k$ largest coefficients in $P$ as $k\mu+\tau$. Then $\tau\ge0$ and $C\ge c(k\mu+\tau)$. Since $\D=M+V-2C$, we have $(\rho+1)V\ge(\rho-1)M+2C$. Set
\[
 (t,\eta)=\begin{cases}(1,2)& n\ \mathrm{even},\\
 (2,4n/(n+1))&n\ \mathrm{odd}.\end{cases}
\]
Substitution gives
\begin{equation}
 \frac{V}{M_P}\ge 1-\frac{tD}{p}+\frac{s(s-1)+\eta\tau}{B}.
 \label{v}
\end{equation}
In fact the numerator over $B$ is $m(m-1)+tb(1-D)+\eta\tau$, and $B+s(s-1)=m(m-1)+tb$. We will show that these necessary conditions force $D=0$.
\newpage
\topic{3\quad A lower bound on edge counts}
Let $N=\binom nq$ and let $\En$ be the sum of squared differences over undirected edges, divided by $N$. The unnormalized graph Laplacian sends the monomial $X_J=\prod_{i\in J} X_i$, with $|J|=j$, to
\[
 j(n+1-j)X_J-(q-j+1)\sum_{i\in J} X_{J\setminus\{i\}} .
\]
To check this, distinguish samples missing zero, one or more than one member of $J$. On the span of degrees through $j$ orthogonal to lower degrees, self-adjointness therefore gives the eigenvalue $j(n+1-j)$. Degree $q$ spans all functions, and these eigenvalues increase through $q\le m$. Hence
\[
 \En\ge nV+(n-2)(V-V_1).
\]
For $q=1$ the last term vanishes. This spectral estimate is also Meng's inequality \cite[Eq.~(3.2)]{meng}, written here for the original function. See Filmus \cite{filmus} for the eigenspaces of the slice. The next step keeps track of edges on which the differences have the opposite orientation to the sign partition.
\labelled{Rounding edges}Choose one uniform $u\in[0,1)$ for the entire slice and put $F(S)=\lfloor f(S)+u\rfloor$. A rounded edge difference has the original sign or is zero. Its mean is the original difference and its expected square is the original absolute difference, at least the original square.
\par Normalize all following counts by the number of cross edges
\[
 Z=B\binom{n-2}{q-1}=nNM_P,
\]
and take expectations over $u$. Write $U_P,U_Q$ for the counts of unequal edges exchanging two labels within the respective groups. On a cross edge let $y$ be the rounded value at the end containing more labels of $P$ minus that at the other end. Write $I_-$ for the count with $y=-1$. The expected normalized sum of $1-y$ is $D$ by the exchange formula on page~\pageref{sign}. Since $y^2=y+2\ind_{\{y=-1\}}$, putting $\Gamma=U_P+U_Q+2I_-$ gives
\[
 h_0V/M_P-eV_1/M_P\le\En/(nM_P)\le1-D+\Gamma.
\]
Using \eqref{v} first, then $H\le D(1-D)$, gives respectively
\begin{align}
 \Gamma+eH-h_0\eta\tau/B&\ge(1+2e-h_0t/p-eD)D+h_0s(s-1)/B,\label{strong}\\
 \Gamma&\ge h_0(1-t/p)D+h_0s(s-1)/B.\label{weak}
\end{align}
\labelled{A second restriction}Each edge lies in exactly one clique with a specified $(q-1)$-set as intersection. In a clique of size $h_q=n-q+1$, the sum of squared differences is at most $h_q^2/4$ by maximizing the convex sum over a unit cube. Hence $\En\le qh_q/4$ and $\En/(nM_P)\le n(n+1)/(4B)$, since $(n-1)h_q\le(n+1)(n-q)$ is equivalent to $2q\le n+1$. The lower bound on $\En$, \eqref{v} and $V_1/M_P\le1-D$ give
\begin{equation}
 B(e-h_0t/p)D\le R_0:=n(n+1)/4-B-h_0s(s-1).
 \label{cap}
\end{equation}
\newpage
\topic{4\quad Lifting an inequality on eleven labels}
\labelled{Lemma 2}Fix \emph{any} partition of eleven labels into $P_0$ of size six and $Q_0$ of size five. For each cross edge put $y=F(S_+)-F(S_-)$, where $S_+$ contains one more label of $P_0$ than $S_-$. A reversal means $y=-1$. On every slice, for every integer-valued function $F$ satisfying the edge constraint, the sum of the two within-group unequal edge counts and twice the reversed cross-edge count is at most $7/6$ times the sum of cross losses $1-y$. All counts here are unnormalized.
\par For sample sizes 1 through 5 the local computation in Section 5 gives coefficients
\[
 1,\qquad 7/6,\qquad 17/15,\qquad15/13,\qquad35/31,
\]
respectively, each with zero additive term. For sizes 6 through 10 complement the sample \emph{and} negate the function so the oriented differences are preserved. Sizes 0 and 11 have no edges. This verification uses neither the sign partition nor \eqref{v}--\eqref{cap}.
\labelled{The lift}Suppose $p\ge6$ and $b\ge5$. Choose uniformly and independently six labels from $P$ and five from $Q$, with union $\Lambda$. Fix the rounding variable. For each feasible outside set $O=S\setminus\Lambda$, the choices inside $\Lambda$ form the entire slice of size $q-|O|$. Apply Lemma 2 with $P_0=P\cap\Lambda$ and $Q_0=Q\cap\Lambda$ and sum over all outside sets. An edge is counted exactly once if both exchanged labels lie in $\Lambda$, and zero times otherwise. The three survival probabilities, for $P$, $Q$ and cross exchanges, are
\[
 \frac{30}{p(p-1)},\qquad\frac{20}{b(b-1)},\qquad\frac{30}{pb}.
\]
Average over $\Lambda$, divide by the third probability and $Z$, and average over the rounding variable. We never recompute the signs on a restricted slice. We get
\[
 \frac b{p-1}U_P+\frac{2p}{3(b-1)}U_Q+2I_-\le\frac76D.
\]
Consequently
\begin{equation}
 \Gamma\le \ell D,\qquad \ell=\frac76\max\left(1,\frac{p-1}b,\frac{3(b-1)}{2p}\right).
 \label{lift}
\end{equation}
\labelled{Excluding large orders}Assume $D>0$. For $n\ge81$, $p\ge41$ and $e\ge79/81$, so the left side of \eqref{cap} is positive. With $\epsilon=n\bmod 2$,
\[
 R_0=(n+\epsilon)/4+(\epsilon+h_0)s-es^2.
\]
If $s\ge(n-1)/10$, then $s\ge8$ and $R_0\le(10s+2)/4+3s-(79/81)s^2<0$, impossible. Thus $b>2(n-1)/5$ and $(p-1)/b<3/2$. Now \eqref{lift} gives $\Gamma/D\le7/4$, whereas \eqref{weak} gives $\Gamma/D\ge(160/81)(1-2/41)>7/4$.
\par For $n=8$ and $10\le n\le80$, the rational scalar checks in Appendix A leave 25 pairs $(n,s)$, all with $n\le17$. We treat them next.
\newpage
\topic{5\quad Two clique partitions and equality}\label{eqcase}
Each edge belongs to one intersection clique $R$ and one union clique $W$ (fixed union of size $q+1$). Its layer is the smaller of the two $P$ counts at its ends. In each clique let $v$ list, layer by layer from 0 to $q$, the four raw quantities within-$P$ unequal count, within-$Q$ unequal count, cross loss and reversal count. Let $w_P,w_Q,\mathsf S,\mathsf I$ denote their sums across layers.
\par For $\alpha_P,\alpha_Q\ge0$, real $\lambda$ and a vector $T$, maximize the following expressions separately in each clique, over all binary colorings:
\[
 \begin{array}{ll}
 R:& (1+\alpha_P)w_P+(1+\alpha_Q)w_Q+2\mathsf I-\lambda\mathsf S-T\cdot v,\\
 W:& T\cdot v .
 \end{array}
\]
The rounded function takes at most two consecutive integers on each clique. Subtracting its local minimum preserves differences. Each edge has the same layer and type in both partitions, so its $T$ terms cancel for every rounding. Thus if $T_*$ is the sum of all local maxima divided by $Z$,
\begin{equation}
 \Gamma+\alpha_P U_P+\alpha_Q U_Q\le\lambda D+T_*.\label{local}
\end{equation}
The five rows with $n=11,s=0$ give $\alpha_P=\alpha_Q=T_*=0$ and the coefficients of Lemma 2. This part of the calculation is purely local.
\labelled{Width budget}For each group $G$, put $h=|G|$, $z=(n-h)/n$. List $\mu-a_i$ in $P$ or $a_i+\nu$ in $Q$ in decreasing order $x_1,\ldots,x_h$. Put $S_i=\sum_{j\le i}x_j$ and $\gamma_i=x_i-x_{i+1}$ for $i<h$. Since $\sum x_i=0$, $-x_h=u_G$ and $x_1\le z(1-D)$,
\[
 \sum_G\sum_{i<h}(i/h)\gamma_i\le D,\qquad S_i\le\min\{iz(1-D),(h-i)D\}.
\]
Summation by parts gives $\sigma_G^2=h^{-1}\sum_{i<h}S_i\gamma_i$. Also $U_G\ge B^{-1}\sum_{i<h}i(h-i)\gamma_i$ by the exchange formula and the triangle inequality. In $P$, $\tau=S_s=\sum_{i<p}(\min(i,s)-is/p)\gamma_i$, taking the empty partial sum as zero.
\par With $K=h_0s(s-1)/B-T_*$, substitute in \eqref{strong} and \eqref{local} and divide by $D>0$. The weights $(i/h)\gamma_i/D$ sum to at most one. Hence
\[
 R(D):=1+2e-h_0t/p-eD-\lambda+K/D\le\max_{G,\,1\le i\le h}J_{G,i}(D),
\]
\[
 J_{G,i}=e\min\left(1-D,\frac{(h-i)D}{iz}\right)-\frac{\alpha_G h(h-i)}B
 -\ind_{\{G=P\}}\frac{h_0\eta}B\left(\min(i,s)-\frac{is}p\right)\frac hi .
\]
The zero term $i=h$ absorbs any unused weight. Appendix A verifies the strict reverse inequality in all remaining cases.
\labelled{Equality}Thus $D=0$. Every original cross difference is one, so $f-L_P$ is constant since cross transpositions generate all permutations. Now \eqref{v} forces $s=0$ or $1$. The former is balanced. In the latter, up to sign and translation take $f=L_Q$, $|Q|=m-1$. Since $\C(L_Q,L_A)=c(|Q\cap A|-|Q||A|/n)$, a best $A$ contains $Q$ and has size $m$. Thus $\D=c(n-1)/n$ and $\Delta=tc/n$. This proves Theorem 1, and $V\le M$ follows from $\D\ge0$. \hfill$\square$
\newpage
\topic{6\quad Small examples and the role of parity}
\noindent For $\Delta>0$, write $R_f=\D/\Delta$. The calculation at the end of Section 5 gives $R_f=n-1$ in even order and $R_f=m$ in odd order for $f=L_A$ with $|A|=m-1$, even at small orders. Can a nonlinear function do better? The following examples give lower bounds. We make no claim of optimality or exhaustive classification here.
\labelled{Three graphs that exceed the linear ratio}Take $q=2$ and let $f$ indicate the edges of a simple graph on $[n]$ with $u$ edges and degrees $d_i$. Its values are zero and one, so it satisfies the edge constraint. Put $N=\binom n2$. Counting edge endpoints gives
\[
 V=\frac{u(N-u)}{N^2},\qquad N\C(f,L_A)=\sum_{i\in A}d_i-\frac{2u|A|}{n}.
\]
For each balanced size take the largest degrees, then maximize over the two sizes to get $C$. Substitution into $R_f=(M+V-2C)/(M-V)$ gives
\begin{center}
\small
\begin{tabular}{@{}clccccc@{}}
\toprule
$n$ & Graph & $u$ & $M$ & $V$ & $C$ & $R_f$\\\midrule
4 & Perfect matching & 2 & $1/3$ & $2/9$ & 0 & $5$\\
5 & Five-cycle & 5 & $9/25$ & $1/4$ & 0 & $61/11$\\
7 & Seven-cycle plus three chords & 10 & $20/49$ & $110/441$ & $4/147$ & $19/5$\\
\bottomrule
\end{tabular}
\end{center}
\noindent In the last row take the cyclic order $1,\ldots,7$ and add $\{1,4\},\{2,5\},\{3,6\}$. Six degrees are three and one is two. The best balanced set uses four of the six degree-three labels. The three ratios exceed $3,2,3$, respectively.
\labelled{A matching construction with ratio three}For $n=2m+1$, $m\ge2$, and $q=m$, distinguish a label $a$ and pair the other $2m$ labels in a matching $\mathcal P$. Put
\[
 F(S)=\ind_{\{a\in S\}}+\sum_{B\in\mathcal P}\ind_{\{B\subseteq S\}} .
\]
This equals $m$ minus the number of pairs met, hence is 1-Lipschitz. Add a new label paired with $a$ and include it in the sample. The number of completed pairs has the same law as for a uniform $(m+1)$-sample on $2m+2$ labels, by transitivity of the matching and averaging over the included label. With $\pi_j=\binom{m+1}j/\binom{2m+2}j$,
\[
 \V F=(m+1)\pi_2+m(m+1)\pi_4-((m+1)\pi_2)^2
       =M\frac{m}{2m-1}.
\]
The normalized covariance score of $a$ exceeds each other score by $m/(2m-1)$, the probability of missing the other label's partner in the exchange formula. Scores sum to zero, so a best balanced set has size $m$ and contains $a$, giving $C=M/(2m-1)$. Thus $\D/\Delta=3$ for every $m\ge2$.
\par At $m=3$ the ratio matches that of the $2\binom72=42$ signed linear examples. Both signs of $F$ give $2\cdot7\cdot15=210$ distinct functions. The scores recover the sign and distinguished label, and the triples through that label attaining the larger value of $F$ recover the pairs. To see nonlinearity, exchange a label $i$ for $a$. The gain is zero if the partner of $i$ is present and one otherwise. A linear count has a fixed gain for this exchange. At $m\ge4$ the same ratio falls below $m$.
\newpage
\topic{Appendix A\quad Exact finite verification}\label{appverify}
\labelled{Scalar test}For $n=8$ and every integer $10\le n\le80$ and $s=0,\ldots,m-1$, check $e>h_0t/p$. If $R_0\le0$ then \eqref{cap} excludes $D>0$ (1,194 pairs). Otherwise put $d=\min(1,R_0/[B(e-h_0t/p)])$. If $p\ge6,b\ge5$ and
\[
 h_0(1-t/p)+h_0s(s-1)/(Bd)>\ell,
\]
then \eqref{weak} and \eqref{lift} contradict each other (365 pairs). The remaining 25 of 1,584 pairs are
\[
\begin{array}{c|cccccccc}
 n&8&10&11&12&13&14&15&17\\\hline
 s&0\!:\!3&0\!:\!3&1\!:\!4&2,3&1\!:\!4&3&1\!:\!4&2,4
\end{array}
\]
where ranges are inclusive. Check every $1\le q\le m$ for these pairs and for $(11,0)$.
\labelled{Decoding the certificate}Each line on the following pages is
\[
 n,\ q,\ s,\ a_0,\ d_0,\ d_1,\ d_1\alpha_P,\ d_1\alpha_Q,\ d_1\lambda,\ d_1T .
\]
The interval ends at $a_0/d_0$ and begins at the preceding endpoint for that triple, initially zero. The vector $T$ has four entries per layer in the order in Section 5. Each triple ends at one. The multipliers serve as explicit witnesses for linear inequalities. Finding them by optimization is unnecessary for verification.
\par For each side of \eqref{local} use the following table. There are $a$ upper and $g$ lower vertices. On side $R$ these add a label of $P,Q$ respectively. On side $W$ they remove a label of $Q,P$ respectively. Sum over feasible nonnegative $a,g$. The last three columns give layers for the two within-group counts and both cross quantities. Skip zero counts.
\begin{center}
\begin{tabular}{@{}cccccc@{}}\toprule
Side & $a+g$ & Multiplicity & $P$ & $Q$ & Cross\\\midrule
$R$ & $n+1-q$ & $\binom pa\binom bg$ & $p-a+1$ & $p-a$ & $p-a$\\
$W$ & $q+1$ & $\binom ba\binom pg$ & $g-1$ & $g$ & $g-1$\\\bottomrule
\end{tabular}
\end{center}
For $0\le r\le a$ upper zeros and $0\le j\le g$ lower ones, the unequal counts $r(a-r),j(g-j)$ give $(w_P,w_Q)$ on $R$ but $(w_Q,w_P)$ on $W$. Loss and reversals are $gr+aj,rj$. Maximize the indicated side's expression in Section 5 over these integer choices, multiply by the multiplicity, sum both sides and divide by $Z$ to get $T_*$. In particular verify the five claims for $(11,0)$ before using the lift.
\par Test $R(D)-J_{G,i}(D)>0$ at the interval ends and any interior breakpoint $iz/(h-i+iz)$. On either piece the difference is an affine function of nonpositive slope plus $K/D$. For $K\ge0$ it is nonincreasing; for $K<0$ it is concave. At zero use the right limit, rejecting $K<0$. Exact fractions give 165 intervals over 148 triples, with least margin $1/19500$ at $(n,q,s)=(15,3,2)$. This includes all five lemma rows, which also pass the interval test.
\newpage
\topic{Verification record and research provenance}\label{credits}
\labelled{Scope}The proof of Theorem 1 consists of Sections 1--5 and Appendix A, including the integer records on the next three pages. Section 6 computes the ratios of specific functions directly. All data needed for the finite argument appear in this paper.
\labelled{Checking the records}Two computations use the table. First verify the five $(11,0)$ rows for Lemma 2 on an arbitrary fixed partition. This needs only the local calculation of $T_*$. Then apply the scalar test and the interval tests for all required triples, including the five rows just used. Here the partition comes from the original coefficients. These signs need not be preserved on any restricted slice.
\par The following intermediate counts can help locate transcription errors. For each triple, start the left endpoint at zero and move it to the right endpoint after each row. Require positive denominators, nonnegative $\alpha_P,\alpha_Q$, strictly increasing endpoints and a final endpoint of one. Check the set of triples against the scalar test and the five lemma rows.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Check & Count\\\midrule
Pairs $(n,s)$ in the scalar test & 1,584\\
Triples from the remaining 25 pairs & 143\\
Additional triples for Lemma 2 & 5\\
Intervals starting at zero with $K>0$ & 107\\
Intervals starting at zero with $K=0$ & 41\\
Intervals starting above zero with $K<0$ & 17\\
\bottomrule
\end{tabular}
\end{center}
\noindent For a separate check of the decoding formulas one can generate the vertices of a representative clique for each composition, enumerate its binary colorings and accumulate the four quantities directly from pairs of vertices. Permutations within $P$ and $Q$ preserve all contributions and act transitively on cliques of a fixed composition on either side.
\labelled{Contributions and AI use}Hidenobu Sugawara directed the research, coordinated the exchange of drafts and objections, and is responsible for the decision to release this manuscript. AI systems generated most of the mathematical arguments, code and text. The project names of the AI tools were Astra (OpenAI, derivations and synthesis), Fable 5.2 (Claude, examples, corrections and computational checks), Carbon and Neon (Gemini, conditioning, spectral estimates, clique bounds and checks), and Fable 5 (Claude, coverage and records). OpenAI Codex assisted in preparing this English draft and replaying computations. Opus 5.5 (Claude) reviewed Theorem 1 in v1a and independently recomputed the Appendix A certificates before seeing the author's code. It then compared both implementations on v1b. GPT-6.2 (OpenAI) reviewed Theorem 1 in v1c and independently checked the 165 records from the TeX source. These are internal checks. No external peer review or formal verification is claimed.
\newpage
\topic{Appendix A continued\quad Rational witnesses}
\noindent\small Each line is a single record. Consecutive pages continue the same table. The format, interval convention and tests are on page~\pageref{appverify}.
\par\medskip
\begingroup
\fontsize{7.6}{10.5}\selectfont
\begin{verbatim}
8 1 0 1 1 1 0 0 1 0 0 0 0 0 0 0 0
8 1 1 1 1 3 0 0 4 0 0 0 0 0 0 0 0
8 1 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0
8 1 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0
8 2 0 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
8 2 1 1 1 3 0 1 4 0 0 0 -2 1 0 -1 2 0 0 0 0
8 2 2 1 1 4 0 0 5 0 0 0 -1 1 0 -1 1 0 0 0 0
8 2 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
8 3 0 1 1 4 0 0 5 0 0 0 -1 1 0 -1 0 0 1 0 0 0 0 0 0
8 3 1 1 1 3 0 0 4 0 0 0 -2 2 0 -1 1 1 1 -2 4 0 0 0 0
8 3 2 1 1 3 0 0 4 0 0 0 0 0 0 0 0 1 -1 -2 4 0 0 0 0
8 3 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
8 4 0 1 1 5 0 0 6 0 0 0 -1 3 0 -1 1 0 0 -1 1 0 3 0 -1 0 0 0 0
8 4 1 1 1 3 0 0 4 0 0 0 0 3 0 -1 0 2 1 -2 4 1 2 -3 6 0 0 0 0
8 4 2 1 1 5 0 0 7 0 0 0 0 0 0 0 0 5 0 -5 6 3 -2 -3 6 1 0 0 0
8 4 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 1 0 -1 2 1 0 0 0
10 1 0 1 1 1 0 0 1 0 0 0 0 0 0 0 0
10 1 1 1 1 3 0 0 4 0 0 0 0 0 0 0 0
10 1 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0
10 1 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0
10 2 0 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
10 2 1 1 1 3 0 0 4 0 0 0 -2 1 0 -1 2 0 0 0 0
10 2 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0
10 2 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
10 3 0 1 1 3 0 0 4 0 0 0 -1 1 0 -1 0 0 1 0 -1 0 0 0 0
10 3 1 1 1 7 0 1 10 0 0 0 0 4 0 -2 0 2 4 -4 7 0 0 0 0
10 3 2 1 1 3 0 0 4 0 0 0 -1 1 0 -1 0 1 1 -2 3 0 0 0 0
10 3 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
10 4 0 1 1 3 0 0 4 0 0 0 -1 1 0 -1 0 0 0 -1 0 0 1 0 0 0 0 0 0
10 4 1 1 1 7 0 1 10 0 0 0 -4 5 0 -2 0 4 2 -4 5 2 5 -6 11 0 0 0 0
10 4 2 1 1 2 0 0 3 0 0 0 0 0 0 0 -1 1 0 -1 1 0 1 -1 1 0 0 0 0
10 4 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
10 5 0 1 1 3 0 0 4 0 0 0 -1 2 0 -1 0 1 0 -1 1 0 1 -1 0 0 2 0 -1 0 0 0 0
10 5 1 1 1 8 0 0 11 0 0 -1 0 8 0 -3 0 6 1 -4 4 4 4 -6 12 2 7 -8 16 0 0 -1 0
10 5 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0 1 0 -1 0 1 1 -2 2 1 2 -3 5 2 0 0 0
10 5 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0 2 0 -2 4 2 2 -1 2 0 0 0 0
11 1 0 1 1 1 0 0 1 0 0 0 0 0 0 0 0
11 1 1 3 10 2 0 1 3 0 0 0 0 0 0 0 0
11 1 1 1 1 1 0 0 1 0 0 0 0 0 0 0 0
11 1 2 1 3 2 0 3 3 0 0 0 0 0 0 0 0
11 1 2 1 1 1 0 1 1 0 0 0 0 0 0 0 0
11 1 3 1 1 3 0 0 4 0 0 0 0 0 0 0 0
11 1 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0
11 2 0 1 1 6 0 0 7 0 0 0 0 1 0 -1 1 0 0 0 0
11 2 1 3 10 4 0 2 6 0 0 0 -4 1 0 -1 2 0 0 0 0
11 2 1 1 1 6 0 3 7 0 0 0 0 0 0 0 0 0 0 0 0
11 2 2 1 3 2 0 3 3 0 0 0 -1 0 0 0 0 0 0 0 0
11 2 2 1 1 4 0 3 5 0 0 0 0 0 0 0 0 0 0 0 0
11 2 3 1 1 3 0 0 4 0 0 0 -1 0 -7 0 0 0 0 0 0
11 2 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
11 3 0 1 1 15 0 0 17 0 0 0 -3 5 0 -3 2 2 3 -4 7 0 0 0 0
11 3 1 3 10 4 0 3 6 0 0 0 -4 2 0 -1 -2 1 2 -2 4 0 0 0 0
11 3 1 1 1 5 0 2 6 0 -3 0 0 0 0 0 0 0 0 0 0 0 0 0 0
11 3 2 1 3 4 0 5 6 0 0 0 -4 2 0 -1 0 1 2 -2 4 0 0 0 0
11 3 2 1 1 4 0 3 5 0 0 0 -1 0 0 0 0 0 0 0 0 0 0 0 0
11 3 3 1 1 3 0 0 4 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
11 3 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
11 4 0 1 1 13 0 0 15 0 0 0 0 7 0 -4 4 5 4 -5 7 2 7 -7 14 0 0 0 0
11 4 1 3 10 4 0 2 6 0 0 0 -4 3 0 -1 -2 2 1 -2 0 1 3 -3 6 0 0 0 0
11 4 1 1 1 11 0 5 13 0 0 0 -4 4 0 -1 0 2 1 -2 3 0 2 -1 1 0 0 0 0
11 4 2 1 3 7 0 9 11 0 0 0 0 7 0 -2 -3 3 2 -3 0 2 9 -6 12 0 0 0 0
11 4 2 1 1 4 0 4 5 0 0 0 0 1 0 0 -1 0 1 0 0 0 1 0 0 0 0 0 0
11 4 3 1 1 7 0 0 10 0 0 0 0 0 0 0 0 0 0 0 -5 2 -1 -2 -1 0 0 0 0
11 4 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
11 5 0 1 1 372 0 0 420 0 0 0 -96 288 0 -96 96 210 64 -140 240 92 90 -138 214 73 308 -292 584 0 0 0 0
11 5 1 3 10 20 0 11 30 0 0 0 0 20 0 -5 -10 15 3 -10 0 10 15 -15 26 5 28 -20 20 0 0 0 0
11 5 1 1 1 21 0 9 25 0 0 0 0 21 0 -7 5 11 4 -7 10 3 6 -5 6 2 13 -8 16 0 0 0 0
11 5 2 1 3 8 0 11 13 0 0 0 0 0 0 0 0 4 0 -2 -4 5 -6 -7 14 2 9 -5 9 0 0 0 0
11 5 2 1 1 8 0 7 10 0 0 0 0 0 0 0 0 4 0 -3 3 1 3 -2 3 1 5 -2 3 0 0 0 0
11 5 3 1 1 34 0 0 48 0 0 0 0 0 0 0 0 0 0 0 0 34 0 -17 7 7 55 -14 27 0 0 0 0
11 5 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
12 1 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0
12 1 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0
12 2 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0
12 2 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
12 3 2 1 1 2 0 0 3 0 -1 0 0 0 0 0 0 0 0 -1 1 0 0 0 0
12 3 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
12 4 2 1 1 2 0 0 3 0 0 0 -1 0 -2 0 -1 1 0 -1 1 0 1 -1 2 0 0 0 0
12 4 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
12 5 2 1 1 2 0 0 3 0 0 0 0 0 0 0 -1 1 0 -1 0 1 1 -1 2 0 1 -1 2 0 0 0 0
12 5 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
12 6 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 -1 1 0 -1 2 1 1 -1 1 0 1 -2 3 0 0 0 0
12 6 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 1 0 -1 2 1 1 -1 2 1 1 -1 2 1 0 0 0
13 1 1 3 10 2 0 1 3 0 0 0 0 0 0 0 0
13 1 1 1 1 1 0 0 1 0 0 0 0 0 0 0 0
13 1 2 1 1 3 0 0 4 0 0 0 0 0 0 0 0
13 1 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0
13 1 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0
13 2 1 3 10 4 0 2 6 0 0 0 -3 1 -1 -1 2 0 0 0 0
13 2 1 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
13 2 2 1 1 3 0 0 4 0 0 0 -2 0 0 0 0 0 0 0 0
13 2 3 1 1 2 0 0 3 0 0 0 0 0 -2 0 0 0 0 0 0
13 2 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
13 3 1 3 10 4 0 2 6 0 0 0 -3 2 0 -1 0 1 2 -2 3 0 0 0 0
13 3 1 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
13 3 2 1 1 5 0 0 7 0 -5 0 -3 0 0 0 -3 1 0 -2 3 0 0 0 0
13 3 3 1 1 5 0 0 7 0 0 0 -2 0 0 0 0 0 0 -1 2 0 0 0 0
13 3 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
13 4 1 3 10 5 0 3 7 0 0 0 -4 3 0 -1 0 2 1 -2 2 1 4 -3 6 0 0 0 0
13 4 1 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
13 4 2 1 1 9 0 0 13 0 0 0 -7 6 0 -2 4 3 0 -3 -1 2 8 -6 11 0 0 0 0
13 4 3 1 1 3 0 0 4 0 0 0 0 0 0 0 0 0 0 0 0 1 0 -1 1 0 0 0 0
13 4 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
13 5 1 3 10 10 0 6 15 0 0 0 0 8 0 -2 -4 6 1 -4 0 4 6 -6 10 2 11 -8 16 0 0 0 0
13 5 1 1 1 5 0 2 6 0 0 0 -2 3 0 -1 0 1 1 -1 0 1 1 -1 1 0 2 -1 3 0 0 0 0
13 5 2 1 1 14 0 0 20 0 0 0 0 0 0 0 -11 7 -50 -5 10 7 2 -10 10 4 30 -13 25 0 0 0 0
13 5 3 1 1 5 0 0 7 0 0 0 0 0 0 0 0 0 0 0 -2 3 0 -2 3 1 0 -2 2 0 0 0 0
13 5 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
13 6 1 3 10 5 0 2 7 0 0 0 0 5 0 -1 -2 4 0 -2 0 3 2 -3 2 2 5 -4 8 1 6 -5 10 0 0 0 0
13 6 1 1 1 6 0 2 7 0 0 0 0 6 0 -1 0 5 1 -2 3 3 1 -3 6 2 3 -2 2 1 6 -4 8 0 0 0 0
13 6 2 3 10 4 0 4 6 0 0 0 0 0 0 0 0 4 0 -2 0 3 2 -3 3 2 4 -2 3 1 4 -3 6 0 0 0 0
13 6 2 1 1 4 0 2 5 0 0 0 0 0 0 0 0 4 0 -2 3 3 1 -3 5 3 3 -3 5 2 3 -2 3 0 0 0 0
13 6 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 -1 1 0 -1 0 1 3 -1 1 0 0 0 0
13 6 4 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 1 0 -2 3 2 2 -2 3 1 0 0 0
14 1 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0
14 2 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
14 3 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
14 4 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
14 5 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
14 6 3 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
14 7 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0 2 0 -2 3 2 1 -1 2 0 1 -1 1 0 1 -1 2 0 0 0 0
15 1 1 1 1 3 0 0 4 0 0 0 0 0 0 0 0
15 1 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0
15 1 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0
15 1 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0
15 2 1 1 1 5 0 0 7 0 0 0 -3 1 -2 -1 -2 0 0 0 0
15 2 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0
15 2 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0
15 2 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
15 3 1 1 1 5 0 2 7 0 0 0 -3 2 0 -1 -2 1 2 -2 0 0 0 0 0
15 3 2 1 1 2 0 0 3 0 -2 0 -1 0 0 0 0 0 0 -1 1 0 0 0 0
15 3 3 1 1 2 0 0 3 0 -1 0 0 0 0 0 0 0 0 0 0 0 0 0 0
15 3 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
15 4 1 1 1 9 0 3 13 0 0 0 -6 5 0 -2 -3 3 1 -3 0 1 5 -5 9 0 0 0 0
15 4 2 1 1 4 0 0 6 0 -19 0 0 2 0 -1 -1 1 1 -1 2 1 1 -2 4 0 0 0 0
15 4 3 1 1 2 0 0 3 0 0 0 -1 0 0 0 -1 0 0 0 0 0 0 0 0 0 0 0 0
15 4 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
15 5 1 1 1 12 0 6 17 0 0 0 -8 8 0 -2 -4 6 1 -4 0 4 6 -6 10 2 11 -8 16 0 0 0 0
15 5 2 1 1 4 0 0 6 0 0 0 -2 0 0 0 -2 1 0 -1 1 1 0 -2 4 1 3 -3 3 0 0 0 0
15 5 3 1 1 2 0 0 3 0 0 0 0 0 0 0 -1 0 0 0 -1 0 0 0 -1 0 0 -1 1 0 0 0 0
15 5 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
15 6 1 1 1 6 0 2 8 0 0 0 -4 5 0 -1 2 4 0 -2 0 3 2 -3 2 2 4 -4 8 1 6 -5 10 0 0 0 0
15 6 2 1 1 7 0 0 10 0 0 0 0 0 0 0 -5 2 -11 -1 -2 3 1 -4 7 3 3 -5 10 1 2 -4 7 0 0 0 0
15 6 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 -1 1 -1 0 0 1 1 -1 1 0 0 -1 2 0 0 0 0
15 6 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
15 7 1 1 1 17 0 7 24 0 0 -1 0 17 0 -3 6 14 0 -6 0 11 4 -9 6 8 9 -12 20 6 17 -15 28 3 23 -18 23 0 0 -1 0
15 7 2 1 1 5 0 0 7 0 0 0 0 0 0 0 0 0 0 0 -3 3 -4 -2 1 3 3 -4 7 2 0 -3 5 1 4 -4 7 0 0 0 0
15 7 3 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0 2 0 -1 0 1 1 -1 1 1 0 -1 1 0 1 -2 3 0 0 0 0
15 7 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
17 1 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0
17 1 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0
17 2 2 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0
17 2 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0
17 3 2 1 1 2 0 0 3 0 0 0 -1 0 0 0 0 0 0 -1 1 0 0 0 0
17 3 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
17 4 2 1 1 4 0 0 6 0 -6 0 -2 2 -2 -1 -1 1 -1 -1 0 1 1 -2 3 0 0 0 0
17 4 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
17 5 2 1 1 4 0 1 6 0 -2 0 -2 0 0 0 -2 1 0 -1 1 1 0 -2 3 1 2 -3 5 0 0 0 0
17 5 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
17 6 2 1 1 2 0 0 3 0 0 0 -1 0 -9 0 0 1 0 -1 1 1 0 -1 1 1 1 -1 2 0 0 -1 2 0 0 0 0
17 6 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
17 7 2 1 1 4 0 0 6 0 0 0 0 0 0 0 -2 3 -4 -1 0 2 1 -2 1 2 2 -3 5 1 3 -2 4 1 2 -3 5 0 0 0 0
17 7 4 1 1 1 0 0 1 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
17 8 2 1 1 4 0 0 6 0 0 0 0 0 0 0 0 4 0 -2 0 3 -4 -2 1 3 1 -3 5 2 3 -3 6 1 1 -3 5 1 3 -3 4 0 0 0 0
17 8 4 1 1 2 0 0 3 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 1 0 -1 2 1 1 -1 2 1 1 -2 2 1 0 0 0
\end{verbatim}
\endgroup
\end{document}